\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLIX}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\norm}[1]{\lVert #1\rVert}

\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-ninth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\cH}{\mathcal H}

\newcommand{\cM}{\mathcal M}
\newcommand{\cX}{\mathcal X}
\newcommand{\cP}{\mathcal P}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\Poi}{\operatorname{Pois}}
\newcommand{\id}{\mathrm{Id}}
\title[Reflection positivity and independence]{Reflection positivity forces independence of Gaussian fields and Poisson point processes on the infinite binary cube}
\hypersetup{pdftitle={Reflection positivity forces independence of Gaussian fields and Poisson point processes on the infinite binary cube}}
\begin{document}
\begin{abstract}
Consider any coupling of a centered Gaussian field and a finite marked Poisson process on the infinite binary cube with uniform spatial intensity. Suppose the covariance of every finite collection of times is bounded on spatial $L^2$. Joint reflection positivity for any infinite family of coordinate flips, with a sign change on the Gaussian field, forces independence of the two histories. We prove the stronger implication from independence across the individual cuts. The proof separates the arguments of a Gaussian Wick polynomial from a tuple of Poisson atoms and controls the remaining terms by a mixed moment estimate. For one fixed pair of marginals we construct a dependent reflection-positive coupling for every finite family of flips.
\end{abstract}
\maketitle

\section{A coupling problem on a binary address space}
One bit of information about a Poisson process can change the conditional
second moment of a Gaussian field by $28.58\%$, even under reflection
positivity across a coordinate cut. Consider the half $B$ of the infinite
binary cube on which the first bit is zero. Let $N_B$ count the Poisson
points in $B$ and let $W=X_{t_*}(B)$ be the Gaussian field integrated
over $B$ at a fixed time. In the coupling of Section~\ref{finite}, take
$J=\{1\}$ and total intensity $\lambda=2\log 2$. Then $N_B$ has mean
$\log 2$, so an empty cell and an occupied cell are equally likely.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Information about $B$ & Second moment of $W$ & Relative change\\
\midrule
No count information & $4$ & $0$\\
$N_B=0$ & $2.856869$ & $-28.58\%$\\
$N_B>0$ & $5.143131$ & $+28.58\%$\\
\bottomrule
\end{tabular}
\end{center}
The conditional means are both zero. The count depends on the magnitude
of one Gaussian component, so the dependence appears in the square.
Section~\ref{witness} derives the rounded values in the table.

A dependent coupling remains possible for every finite choice of cuts
with these same marginals. Joint reflection positivity along
any infinite set of coordinates forces independence of the entire histories.

Let $Z=\{0,1\}^{\N}$ with fair product measure $\mu$. Let $r_j$ flip bit $j$ and put $Z_j^a=\{z:z_j=a\}$ for $a=0,1$. The time set $T$ may be any nonempty set. Let $X_t(f)$ be a centered jointly Gaussian real family, linear in $f\in L^2(\mu;\R)$ in mean square. For every finite list $t_1,\ldots,t_m$ assume that there is a finite constant $K$ such that
\begin{equation}\label{covariance}
 \E\left|\sum_{a=1}^m X_{t_a}(f_a)\right|^2
       \le K\sum_{a=1}^m\norm{f_a}_{L^2(\mu)}^2 .
\end{equation}
Write $X_t(B)=X_t(\ind_B)$. Let $\Pi$ be a Poisson random measure on $Z\times\cM$ of intensity $\mu\otimes\nu$, where $\cM$ is a standard Borel mark space and $\lambda=\nu(\cM)<\infty$. A mark may record a lifetime interval, a type and additional data. Spatial positions are almost surely distinct. The law of $(X,\Pi)$ can be any coupling of these marginals.

For $A\subseteq Z$ measurable, write $\cX(A)$ for the sigma-field generated by $X_t(f)$ with $f$ supported in $A$, at all times. Write $\cP(A)$ for the sigma-field of $\Pi$ restricted to $A\times\cM$. A history is the corresponding generated sigma-field. We work modulo null sets throughout, adjoining all null sets of the ambient probability space to each sigma-field. We take the spatial reflection
\begin{equation}\label{action}
 (\theta_j X)_t(f)=-X_t(f\circ r_j),\qquad
 \theta_j\Pi=(r_j\times\mathrm{id}_{\cM})_*\Pi .
\end{equation}
We impose no time reflection. A measure-preserving involution of the mark space can also accompany the flip.

For bounded complex tests $F,H$ of the two restrictions to $Z_j^0$, define
\[
 [F,H]_j=\E\!\left[\overline{F(\theta_j X,\theta_j\Pi)}\,H(X,\Pi)\right].
\]
Joint reflection positivity at $j$ means that this form is Hermitian positive semidefinite for all such tests. One may use the algebra of bounded cylinder tests and extend by bounded monotone approximation. The test class includes functions of both fields on the same side.

\begin{thm}\label{independence}
Let $J\subseteq\N$ be infinite. Suppose that for every $j\in J$ and $a=0,1$,
\begin{equation}\label{cross}
 \cP(Z_j^a)\quad\text{and}\quad\cX(Z_j^{1-a})
 \quad\text{are independent}.
\end{equation}
Then $\cP(Z)$ and $\cX(Z)$ are independent. Joint reflection positivity at every $j\in J$ implies \eqref{cross}, and hence the same conclusion.
\end{thm}

The set $J$ may have zero natural density. It need not separate every pair of addresses. In Section~\ref{finite} we give fixed, nondegenerate marginals admitting a dependent coupling for each finite $J$. Thus infinitude is sharp for this class of marginals. The dependent coupling may change with $J$.

\subsection{Background}
Reflection positivity is used here as positivity of a form on one half of a system, as in the general formulation of Jaffe and Janssens \cite{JJ}. The independence of Gaussian and pure-jump parts of an infinitely divisible law yields disjointness under infinitely divisible joinings, discussed by Roy \cite[p.~15]{Roy}. Janvresse, Roy and de la Rue \cite[Theorem 5.14]{JR} obtain disjointness from standard Gaussian systems for Poisson suspensions under specified dynamical hypotheses and a measurable law of large numbers. We assume neither joint infinite divisibility nor a measure-preserving time dynamics. The restrictions on the coupling in Theorem~\ref{independence} concern opposite spatial halves. The Gaussian marginal itself may have correlations across every cut.

\subsection{The zero-norm argument}
For a bounded centered test $Y$ of $\Pi$ on $Z_j^0$ we have $[Y,Y]_j=0$. Indeed, the two Poisson restrictions are independent and their aligned laws agree. By Cauchy--Schwarz, $[Y,H]_j=[H,Y]_j=0$ for every joint half-side test $H$. Taking $H$ to depend only on the Gaussian field gives both assertions of \eqref{cross}, since the involution identifies the two sides. This step uses the full reflection form. Vanishing of mixed covariances of linear observables alone would give a weaker statement.

\section{Two moment estimates}
Fix finitely many times as in \eqref{covariance} and set $S=\{1,\ldots,m\}\times Z$ with measure $\sigma$ equal to counting measure times $\mu$. Write $X(f)=\sum_a X_{t_a}(f_a)$. Let $\cH$ be the completion under the covariance inner product, after quotienting its null space. The natural map $L^2(\sigma)\to\cH$ has norm at most $\sqrt K$.

For a tensor $f_1\otimes\cdots\otimes f_n$ let $I_n$ be the Wick product of the $X(f_i)$, defined by taking the coefficient of $u_1\cdots u_n$ in
\[
 \exp\!\left(X\Big(\sum_i u_i f_i\Big)
      -\tfrac12\Big\|\sum_i u_i f_i\Big\|_{\cH}^2\right).
\]
Extend linearly to finite tensor sums. We will only need bounded cylinder kernels, constant on a finite partition by bits and time indices. For $n\ge1$ these polynomials have mean zero. If the kernel is supported on tuples lying entirely in one half, it expands as a finite sum of tensors of indicators in that half. Its Wick polynomial is measurable on that side.

\begin{lem}\label{wick}
For every even integer $p\ge2$ and every real cylinder kernel $f$ of order $n$,
\[
 \norm{I_n(f)}_p\le C_{n,p}K^{n/2}\norm f_{L^2(\sigma^n)} .
\]
\end{lem}
\begin{proof}
For $p$ Gaussian exponentials as above, taking expectation of their product leaves the exponential of the sum of the pairwise inner products between distinct groups of variables. Extracting coefficients pairs the $np$ slots with no pair internal to a single group. Each pairing contracts $p$ copies of the image of $f$ in $\cH^{\otimes n}$ and has absolute value at most the product of their Hilbert norms. To see this, join two tensors and contract all indices joining them. Flattening the shared indices into one index gives matrix multiplication, whose Hilbert--Schmidt norm is bounded by the product of the two Hilbert--Schmidt norms by Cauchy--Schwarz. Iterate, using tensor products between disconnected groups. All computations occur in the finite span of the factors of $f$. The number of pairings is at most $(np)^{np/2}$. The tensor power of the natural map has norm at most $K^{n/2}$. Taking $p$th roots gives the bound.
\end{proof}

For $l\ge1$ and bounded measurable $g$ on $(Z\times\cM)^l$, define
\[
 Y=\sum_{(\xi_1,\ldots,\xi_l)\in\Pi^l_{\ne}}g(\xi_1,\ldots,\xi_l),
\]
where the sum is over ordered tuples of distinct atoms. Select any $k$ distinct coordinates from $J$. They partition $Z$ into $2^k$ boxes of mass $2^{-k}$. For an ordered list $\mathbf D=(D_1,\ldots,D_l)$ of boxes, let $Y_{\mathbf D}$ keep the terms whose $i$th spatial coordinate belongs to $D_i$. Repetitions of boxes are allowed.

\begin{lem}\label{poisson}
Uniformly in $k$ and the list,
\[
 \E|Y_{\mathbf D}|+\E|Y_{\mathbf D}|^2\le C\,2^{-kl},\qquad
 \norm{Y_{\mathbf D}}_{p/(p-1)}\le C_p\,2^{-kl(1-1/p)}
 \quad (p\ge2).
\]
The constants may depend on $l,\lambda$ and $\norm g_\infty$.
\end{lem}
\begin{proof}
For the number of ordered tuples the expectation is $(\lambda2^{-k})^l$, by the falling factorial moments of independent Poisson box counts. For the square classify pairs of tuples by the matching of shared atoms. An incompatible box requirement contributes zero. A compatible matching involves some $b$ distinct atoms with $l\le b\le2l$ and contributes $(\lambda2^{-k})^b$ before the bound on $g$. There are finitely many matchings. Finally $u^q\le u+u^2$ for $u\ge0$ and $1\le q\le2$.
\end{proof}

\section{Separating tuples of positions}
\begin{proof}[Proof of Theorem~\ref{independence}]
The zero-norm argument established the last implication. Assume \eqref{cross}. Fix $n,l\ge1$, a bounded cylinder kernel $f$ of order $n$ and a factorial test $Y$ of order $l$. We prove
\begin{equation}\label{zero}
 \E[I_n(f)Y]=0 .
\end{equation}
Each list $\mathbf D$ is an $l$ by $k$ binary array. Let $r(\mathbf D)$ count its constant columns. In a constant column the $l$ Poisson positions all lie on one side. If the $n$ spatial arguments of $f$ all lie on the opposite side, that part of the kernel has mean-zero Wick integral independent of $Y_{\mathbf D}$ by \eqref{cross}. To avoid multiple counting partition this part by the first separating column in the chosen order. The restriction for each piece is a cylinder kernel supported entirely on the indicated Gaussian half. The additional requirements on earlier columns are conditions on the same arguments, so they do not change this measurability.

Let $f_{\mathbf D}$ be the kernel left after these pieces are removed. Under $\mu^{\otimes n}$ each constant column has probability $2^{-n}$ of separation, independently across columns. Consequently
\[
 \norm{f_{\mathbf D}}_{L^2(\sigma^n)}
 \le m^{n/2}\norm f_\infty(1-2^{-n})^{r(\mathbf D)/2}.
\]
Here the probability calculation uses the product measure on kernel arguments. It makes no spatial independence assumption on the Gaussian field. By the two lemmas and H\"older's inequality, for any fixed even $p$,
\begin{align*}
 |\E[I_n(f)Y]|
 &\le \sum_{\mathbf D}|\E[I_n(f_{\mathbf D})Y_{\mathbf D}]|\\
 &\le C_p\,2^{-kl(1-1/p)}
       \sum_{\mathbf D}(1-2^{-n})^{r(\mathbf D)/2}.
\end{align*}
In the uniform average over the $2^{kl}$ arrays, the number of constant columns has distribution $\operatorname{Bin}(k,2^{1-l})$. Thus
\begin{equation}\label{decay}
 |\E[I_n(f)Y]|
 \le C_p\left[2^{l/p}
 \left(1-2^{1-l}(1-\sqrt{1-2^{-n}})\right)\right]^k .
\end{equation}
With $n,l$ fixed the parenthesis is strictly below one. Choose an even $p$ large enough to make the bracket less than one and then let $k$ grow along the chosen infinite set. Neither the left hand side nor $C_p$ depends on $k$. This proves \eqref{zero}.

We finish the passage to histories explicitly. Polynomials in a finite list of Gaussian variables are spanned by Wick products and constants by the triangular generating formula. Polynomials in counts on a finite measurable partition are spanned by factorial sums and constants, using products of falling factorials. These polynomial spaces are dense in their respective finite-dimensional $L^2$ spaces. Indeed a square-integrable function orthogonal to every polynomial gives a finite signed measure by weighting the law. Its exponential transform is entire by Cauchy--Schwarz and the exponential moments of these laws. All derivatives at the origin vanish, so its Fourier transform vanishes and the measure is zero.

Finite cylinder indicators are dense in spatial $L^2$, and \eqref{covariance} gives mean-square approximation of the Gaussian tests. Finite lists of times and finite partitions generate the two history sigma-fields. A monotone class argument gives density of the corresponding bounded cylinder functions. Hence \eqref{zero} extends by Cauchy--Schwarz under the coupling to factorization of expectations for arbitrary square-integrable tests of the separate histories. In particular it applies to indicators. This proof uses every finite list of times directly and requires no choice of a countable set of observation times.
\end{proof}

\subsection{A finite comparison}
For $n=l=2$ and three selected bits, the arrays have $r=0,1,2,3$ constant columns with multiplicities $8,24,24,8$ among the 64 possibilities. The mean surviving fraction of the Gaussian support is
\[
 2^{-6}\sum_{\mathbf D}(3/4)^{r(\mathbf D)}
 =(7/8)^3=343/512.
\]
Thus a positive fraction of the tuples still escape separation at this depth. In \eqref{decay} the square root of the support fraction enters before averaging. Using only second moments on both sides would introduce the factor $2^{kl/2}$, too large for this example.

\section{A fixed pair of marginals and the finite-cut obstruction}\label{finite}
The following covariance occurs in the binary address model of the Complex Geometry of Integers. Let $D$ act by independently flipping each input bit with probability $1/4$ and averaging the output function. On a Walsh function $w_A(z)=(-1)^{\sum_{j\in A}z_j}$ for finite $A\subset\N$ it has eigenvalue $2^{-|A|}$. These functions form an orthonormal basis by finite-cube Fourier expansion and cylinder density. Thus $0\le D\le\id$. Fix a nonempty bounded time interval $T$ and the centered Gaussian law
\begin{equation}\label{example}
 \E X_t(f)X_s(g)=\ee^{-|t-s|}
 \left\langle f,\left(24\id-\tfrac{64}{3}D\right)g\right\rangle .
\end{equation}
The operator is positive, of norm at most 24. The time kernel is positive since it is the inner product on $L^2(\R)$ of
$\sqrt2\,\ee^{-(t-u)}\ind_{\{u\le t\}}$ and its counterpart for $s$. Thus this prescription defines a Gaussian family and satisfies \eqref{covariance}, for instance with $K=24m$. Keep a Poisson law as above with $0<\lambda<\infty$ and trivial action on the marks.

\begin{thm}\label{sharp}
For the fixed marginals just specified, the product law is reflection positive at every coordinate. For any $J\subseteq\N$, it is the only coupling reflection positive at all coordinates of $J$ if and only if $J$ is infinite.
\end{thm}

\begin{lem}\label{gauss}
Let $(U_s)_{s\in S}$ and $(V_s)_{s\in S}$ be centered real families
with the same law after reflection alignment. Assume that the two families
are \emph{jointly Gaussian}, so that every finite list drawn from their
union is Gaussian. If the matrix
$C=(\E[U_{s_i}V_{s_j}])_{i,j=1}^m$ is symmetric positive semidefinite
for every finite list $s_1,\ldots,s_m$, then the aligned reflection form
is positive semidefinite on all bounded tests of either half.
\end{lem}
\begin{proof}
Write $U,V$ for the two vectors on a common finite list and $A$ for
their common covariance. Since $\operatorname{Cov}(U-V)=2(A-C)$, the
matrix $A-C$ is positive semidefinite. Take independent centered Gaussian
vectors $Z_0,Z_1,Z_2$ with covariances $C,A-C,A-C$, respectively.
The pairs $(U,V)$ and $(Z_0+Z_1,Z_0+Z_2)$ are centered jointly Gaussian
with the same block covariance
$\left(\begin{smallmatrix} A&C\\ C&A\end{smallmatrix}\right)$,
hence have the same law. Conditional independence given $Z_0$ in the
second representation gives
\[
 \E[\overline{F(U)}F(V)]
 =\E\left|\E[F(Z_0+Z_1)\mid Z_0]\right|^2\ge0.
\]
Approximation by bounded cylinder tests in the common marginal $L^2$
and Cauchy--Schwarz extend the identity of quadratic forms to all
bounded tests.
\end{proof}

We also use two elementary operations. An independent product of reflection-positive pairs is reflection positive. For finite sums of products of half-tests the assertion follows by taking entrywise products of their positive Gram matrices, which are Gram matrices of tensor products. Bounded approximation gives the general assertion. A map acting separately on the halves and commuting with reflection preserves positivity by pullback of tests.

\begin{proof}[Proof of Theorem~\ref{sharp}]
Split $X=Y+Z'$ into independent Gaussian fields with time kernel $\ee^{-|t-s|}$ and spatial covariances
\[
 Q_Y=\tfrac83\id,\qquad Q_{Z'}=\tfrac{64}3(\id-D).
\]
The white spatial part $Y$ has independent restrictions to disjoint cells and is invariant in law under sign and bit flips. For $Z'$ fix a coordinate $j$. Identify either half with the cube on the other bits, endowed with its probability measure $\mu_{-j}$. For tests $f,g$ on the zero half the signed, reflected cross-covariance is
\begin{equation}\label{across}
 \E\big[-Z'_t(f\circ r_j) Z'_s(g)\big]
 =\tfrac83\,\ee^{-|t-s|}\langle f,D_{-j}g\rangle_{L^2(\mu_{-j})},
\end{equation}
where the functions on the left are extended by zero from their original half, and $D_{-j}$ is the noise operator on the remaining bits. The identity part gives zero across the cut. The factor is $(64/3)(1/2)(1/4)$, from the half mass and the crossing probability. With unnormalized half measure the coefficient is $16/3$. The right side is positive semidefinite by the Walsh eigenvalues and positivity of the time kernel. The two aligned restrictions of $Z'$ have identical laws by invariance
of the covariance under the bit flip. They are jointly Gaussian because
the signed reflection and the restrictions act linearly on the same
Gaussian family. Lemma~\ref{gauss} therefore applies. The independent Poisson halves have identical aligned laws. The two operations now prove positivity of the product coupling. For infinite $J$ uniqueness follows from Theorem~\ref{independence}.

Fix a finite $J$ and partition the cube by these bits into cells $B$ of mass $m_B=2^{-|J|}$. Choose $t_*\in T$. Let $F_+$ be the distribution function of the absolute value of a standard normal variable and $F_B^{-1}$ the generalized quantile of $\Poi(\lambda m_B)$. Define
\begin{equation}\label{couple}
 N_B=F_B^{-1}\left(F_+\left(
 \frac{|Y_{t_*}(B)|}{\sqrt{(8/3)m_B}}\right)\right).
\end{equation}
The arguments of the quantiles are independent uniforms. In each cell, given $Y$, sample $N_B$ points independently with common law
$(\mu|_B/m_B)\otimes(\nu/\lambda)$, using independent auxiliary randomness across cells. This gives exactly the prescribed Poisson marginal. For example, on each measurable subdivision of a cell, conditional multinomial counts mixed with the Poisson total give independent Poisson counts of the required means.

At each $j\in J$, the two halves of $(Y,\Pi)$ are independent because they consist of disjoint families of independent cell data. Their aligned laws agree because \eqref{couple} uses absolute values and the spatial sampling is uniform. The reflected quadratic form is therefore a squared modulus. Choose $Z'$ independently of this entire pair, then add it to $Y$. The two operations above give the required joint reflection positivity for $(X,\Pi)$.

Nevertheless
\[
 \cov\bigl(N_B,X_{t_*}(B)^2\bigr)
 =\cov\bigl(N_B,Y_{t_*}(B)^2\bigr)>0.
\]
The equality follows from independence and centering of $Z'$. For the inequality take two independent copies of $|Y_{t_*}(B)|$. Twice the covariance is the expected product of the differences of the two nondecreasing functions in question. The square is strictly increasing and the quantile gives a nonconstant count, so the product is positive with positive probability. This construction also covers $J=\varnothing$ with one cell.
\end{proof}

The counterexample uses a fixed time in a bounded window. It preserves the entire marginal histories and imposes no joint time-stationarity condition.

\subsection{An observable witness with one cell count}\label{witness}
For a concrete choice take $\lambda=2^{|J|}\log 2$ so that each count has mean $\log 2$. In \eqref{couple} the event $N_B=0$ is then the event
$|Y_{t_*}(B)|\le m_+\sqrt{(8/3)m_B}$, where $m_+$ is the median of the absolute value of a standard normal variable. If $\varphi$ is the standard normal density, integration by parts gives
\[
 \E[X_{t_*}(B)^2\mid N_B=0]-\E X_{t_*}(B)^2
 =-\tfrac{32}{3}m_B m_+\varphi(m_+).
\]
Indeed $2\int_0^{m_+}u^2\varphi(u)\,du=1/2-2m_+\varphi(m_+)$, and the independent component contributes the same variance on both sides. This one-bit event detects the dependence without resolving individual positions in the cell.

For the opening example $m_B=1/2$ and the first bit stays fixed under
the noise operator with probability $3/4$. Hence
$\langle\ind_B,D\ind_B\rangle=3/8$ and \eqref{example} gives
$\E W^2=24/2-(64/3)(3/8)=4$. The conditional means vanish by symmetry
of $Y_{t_*}(B)$ and independence of the centered field $Z'$.
Since the two events have equal probability,
\[
 \E[W^2\mid N_B=0]=4-d,\qquad
 \E[W^2\mid N_B>0]=4+d,\qquad
 d=\tfrac{16}{3}m_+\varphi(m_+).
\]
Writing $\Phi$ for the standard normal distribution function gives
$m_+=\Phi^{-1}(3/4)$ and $100d/4=28.578272\ldots$.
This percentage describes the specified coupling at $t_*$.

\section{Observation through cylinder phases}
For the law \eqref{example} fix a real $b\ne0$. Suppose the Gaussian observations at every time are the phases
$\exp(\ii b X_t(B))$ for every finite binary cylinder $B$. On either side of any coordinate cut, the phases of cylinders contained in that half generate the same completed sigma-field as the corresponding field values.

Indeed a depth-$k$ prefix cylinder $C$ has variance at most $24\cdot2^{-k}$. The Gaussian tail bound gives
\[
 \Prb\left(\max_{C\text{ of depth }k}|bX_t(C)|\ge\pi\right)
 \le 2^{k+1}\exp\left(-\frac{\pi^2 2^k}{48b^2}\right).
\]
The series over $k$ converges. At each fixed time, almost surely all sufficiently fine phases have principal arguments equal to the unwrapped values $bX_t(C)$. For a cylinder $B$, summing those arguments over its depth-$k$ subcylinders and dividing by $b$ recovers $X_t(B)$ eventually. Finite additivity holds simultaneously for these countably many subdivisions by the linearity assumption. The reconstruction uses only subcylinders of $B$.

\newpage
This proves equality of completed sigma-fields generator by generator. For a simultaneous path statement one may use a countable dense subset of $T$ and a continuous version for each cylinder, available here from the fourth moment bound $O(|t-s|^2)$ on increments. Reflection on phases acts by bit flip and complex conjugation. The reconstruction commutes almost surely with this action on each finite list. Thus joint reflection positivity of the full local phase observations and the marked process suffices in Theorem~\ref{independence} for \eqref{example}. A single cosine of the total field cannot supply this lifting argument, since it is unchanged by a global sign change.

\section*{Reproducibility}
The \texttt{anc/} directory contains Python programs, instructions and
the run log. Rational bounds for the normal quantile and truncated second
moment certify the rounding in the opening table. The other checks cover
finite coordinate arrays and the finite-dimensional Walsh and reflection
identities. The independence and uniqueness assertions follow from the
proofs above.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the one-cut counterexample for the opening discussion and requested that the joint Gaussian hypothesis and its role in the proof of Lemma 4.2 be made explicit.

OpenAI's ChatGPT and Codex assisted with the mathematical analysis, proof review, verification programs, numerical checks and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}